\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.48in,textheight=9.10in,centering,
  headheight=14pt,headsep=17pt,footskip=28pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Deterministic Worst-Case Fully Dynamic Connectivity without Expander Decompositions},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Dynamic graph algorithms and data structures}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\polylog}{\operatorname{polylog}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}

\makeatletter
\def\ps@paper{%
  \def\@oddhead{\small\textsc{Qian Peng and Peiwei Wu}\hfil
     \textit{Deterministic Fully Dynamic Connectivity}}%
  \let\@evenhead\@oddhead
  \def\@oddfoot{\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\renewcommand{\@maketitle}{%
  \begingroup\centering
  {\LARGE\bfseries\@title\par}\vspace{11pt}
  {\large\@author\par}\vspace{5pt}
  {\normalsize\@date\par}\endgroup\vspace{6pt}}
\makeatother
\title{Deterministic Worst-Case Fully Dynamic Connectivity\\
without Expander Decompositions}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}\qquad Peiwei Wu}
\date{2027-01-02; revised 2027-01-03}

\begin{document}
\maketitle

\begin{abstract}
We give a deterministic fully dynamic connectivity algorithm for initially
empty simple undirected graphs on $n$ vertices with worst-case update time
$2^{\sqrt{2\gamma\log_2 n}}\log^{O_\gamma(1)}(2n)$ for every fixed rational
$\gamma>1$. The bound is $2^{\sqrt{(7/2)\log_2 n}}\log^{O(1)}(2n)$ at
$\gamma=7/4$. Queries take $O(\log n)$ worst-case time, initialization
takes $O(n)$ time, and storage is $(n+m)\log^{O_\gamma(1)}(2n)$ words
for the current edge count $m$. At most two edges of the explicit
spanning forest change per update.

Instead of decomposing the graph into expanders, we certify that certain
non-tree edges can be omitted from a replacement search. A certificate
uses other edges and jumps between ranks in an Euler tour. Sharing walks
saves space but lets one broken gap invalidate many omissions. We balance
these dependencies over windows of consecutive steps, avoiding a
$\sqrt{\log\log n}$ factor in the exponent. Aligned rebuilds replay
updates locally, so releases add across levels.

For prefix-respecting static pairing rules with explicit restoration, we
prove a single-fault lower bound of $2^{\sqrt{2\ell}-O_C(\log(2\ell))}$
distinct restorations in terms of the bit width of a vertex rank, even
on a matching. We also give a conditional reduction from edge-disjoint
cycle finding. Deterministic polylogarithmic worst-case updates remain open.
\end{abstract}

\section{Introduction}\label{sec:intro}

Deleting a forest edge leaves two trees. To reconnect them we need only
one non-tree edge across the cut, but to conclude that none exists we
must account for every edge we chose not to inspect.

Consider a forest tour with vertex order $0,1,\ldots,7$ and non-tree
edges, or \emph{chords}, $(0,6)$, $(1,7)$, $(2,3)$, and $(4,5)$. We
could omit $(0,6)$ as long as the tour stays intact between ranks $0$
and $6$. This certificate fails at any of six gaps. A different
certificate for $(0,6)$ uses $(1,7)$ as an anchor: jump across $[0,1)$,
follow the anchor, and close the remaining virtual edge $(7,6)$ by
jumping across $[6,7)$. If $(0,6)$ crosses a cut, so must $(1,7)$,
provided the gaps $[0,1)$ and $[6,7)$ are intact. No interior gap
matters. Thus $(0,6)$ can stay out of the search as long as we keep
$(1,7)$ and those two gaps survive.

The difficulty is sharing. If many walks use the same anchor, deleting
it may put all their chords back into the search at once. Even modest
sharing at each step can compound across steps. We bound this cost by
choosing anchors according to the dependencies they have inherited.

\begin{theorem}[Deterministic worst-case fully dynamic connectivity]\label{thm:main}
Let $\gamma>1$ be any fixed rational number. On a uniform word RAM with
$\Theta(\log(2n))$ bits per word, an initially empty simple undirected
graph on $n\ge 2$ labelled vertices admits a deterministic data
structure handling arbitrary online sequences of edge insertions, edge
deletions, and pairwise connectivity queries with worst-case times
\[
  2^{\sqrt{2\gamma\log_2 n}}\log^{O_\gamma(1)}(2n)
  \quad\text{per update},\qquad
  O(\log n)\quad\text{per connectivity query},
\]
$O(n)$ empty initialization time, and $(n+m)\log^{O_\gamma(1)}(2n)$
words of storage, where $m$ is the \emph{current} number of edges. At
every update boundary the data structure maintains an explicit spanning
forest that changes by at most two edges per update. In particular,
setting $\gamma=7/4$ yields update time
$2^{\sqrt{(7/2)\log_2 n}}\log^{O(1)}(2n)$.
\end{theorem}

The algorithm needs no outer sparsification tree. A variant routes each
update along one path in a static binary edge trie of depth
$\lceil\log_2(n^2)\rceil$. It sends at most one deletion and one
insertion across each link, with the same update exponent, query and
initialization times, and current-edge space up to polylogarithmic factors.

How much of the $\sqrt{2\log_2 n}$ scale comes from pairing chords?
Even on a matching, one broken gap can force enough distinct restorations
to make $\sqrt{2}$ the infimum leading constant for prefix-respecting
static pairing with explicit restoration. This is a restriction on how
certificates are built and repaired, not a lower bound for dynamic
connectivity. The $\sqrt{2AX}$ versus $2\sqrt{AX}$ tradeoff for
independent recursive copies has a different source: it counts repeated
work, not broken certificates.

On the same ordered inputs, edge-disjoint cycles give certificates
with much less sharing. The issue is how fast we can find them.
Under the parameter assumptions of Section~\ref{sec:shortcycle}, a
deterministic static routine finding $\Omega(k/J)$ edge-disjoint cycles
on $k$-edge multigraphs of maximum degree $32$ and at most $k/4$
vertices in $O(kU)$ time and $O(k\polylog n)$ space would give
$O(U\polylog n)$ worst-case dynamic connectivity updates.

\subsection{Related work and positioning}\label{sec:related}

The distinction between a bound on every update and a bound in
expectation matters even when queries are always correct. There is a
second distinction for randomized algorithms: the next update may or
may not depend on previous answers.

Kapron, King, and Mountjoy~\cite{kkm} gave the first polylogarithmic
worst-case algorithm, achieving $O(\log^5 n)$ Monte Carlo update time
against an oblivious adversary. Gibb, Kapron, King, and
Thorn~\cite{gkkt} improved this to $O(\log^4 n)$ randomized worst-case
update time in $O(n\log^2 n)$ space. Against adaptive adversaries,
Wulff-Nilsen~\cite{wn} broke the $O(\sqrt{n})$ barrier with a Las Vegas
$O(n^{1/2-c})$ worst-case bound (expected and with high probability),
and Nanongkai, Saranurak, and Wulff-Nilsen~\cite{nsw} reached Las Vegas
$n^{o(1)}$ worst-case time with high probability via dynamic expander
decompositions.

Meierhans and Probst Gutenberg~\cite{mg} obtained polylogarithmic
\emph{expected} worst-case update time. Their deterministic reduction
uses a hierarchy of low-congestion connectivity edge sparsifiers rebuilt
at predetermined times. An update sends at most one deletion and a
bounded number of repair insertions down the hierarchy. With known
deterministic static expander decompositions, the same reduction yields
deterministic subpolynomial worst-case updates. Meierhans, Probst
Gutenberg, and Yeh~\cite{mgy} achieved
polylogarithmic worst-case update time with high probability against an
adaptive adversary for connectivity, minimum spanning tree, and $2$-edge
connectivity; their only randomized component is static expander
decomposition, so obtaining deterministic polylogarithmic worst-case
updates from~\cite{mgy} remains conditional on a corresponding
deterministic static expander-decomposition primitive.

For deterministic connectivity, Chuzhoy, Gao, Li, Nanongkai, Peng, and
Saranurak~\cite{balanced} first obtained unconditional subpolynomial
worst-case updates. Their Theorem~1.5 and Corollary~6.2 give an
$n^{o(1)}$ bound via balanced cuts and expander decompositions. In their
reduction from~\cite{nsw}, Lemma~6.3 exhibits a $\log\log n$ dependence
in the exponent of the decomposition parameter alongside a pruning
factor $\pi(\gamma)$. Related ingredients include deterministic worst-case
expander pruning by Meierhans, Probst Gutenberg, and
Saranurak~\cite{pruning} and the deterministic static expander
decomposition of Chang and Saranurak~\cite{chang} with running time
$m\cdot 2^{O(\sqrt{\log n\log\log n})}\cdot \mathrm{poly}(\varepsilon^{-1})$
(at sparsity parameter $\varepsilon$). Goranci, R\"acke,
Saranurak, and Tan~\cite{hierarchy} gave deterministic $n^{o(1)}$
worst-case connectivity with fast queries through expander hierarchies.

For fully dynamic minimum cut, the size of the cut and the way update
costs are charged both matter. Jin, Sun, and Thorup~\cite{jst} gave a
deterministic subpolynomial worst-case algorithm for exact minimum cuts
of size $c=(\log n)^{o(1)}$. El-Hayek, Henzinger, and Li~\cite{ehl25}
gave a randomized \emph{amortized} subpolynomial algorithm for
$(1+o(1))$-approximate minimum cut, and in subsequent work~\cite{ehl26}
gave a deterministic exact algorithm for superpolylogarithmic minimum
cuts with an \emph{amortized} update guarantee, together with a randomized
weighted approximation. These bounds do not give deterministic
worst-case connectivity updates.

We share with~\cite{mg} the hierarchy, the periodic rebuilds and the
distinction between a deletion and the insertions it causes. What we
balance is different: we count the descendants of each shared walk in
an ordered set of chords of arbitrary degree. Balancing over windows
rather than individual steps avoids a $\sqrt{\log\log n}$ factor in the
exponent and gives the leading term $\sqrt{2\gamma\log_2 n}$ for every
fixed rational $\gamma>1$. Replaying each log locally and reclaiming
storage as versions expire gives $(n+m)\log^{O_\gamma(1)}(2n)$ space
with $O(n)$ empty initialization.

\begin{remark}[Relation to the initial release]\label{rem:v1}
The initial 2027-01-02 release of this manuscript
(\doi{10.5281/zenodo.25893852}{DOI:10.5281/zenodo.25893852}) used
simple-cycle parity pairing on a path to obtain deterministic
$O(2^{2\sqrt{2\log_2 n}}\log^6(2n))$ worst-case updates with $O(n^2)$
preprocessing time and $O(n^2)$ words. This 2027-01-03 revision allows
closed walks to share subwalks and balances the resulting dependencies
over windows, obtaining the exponent constant $\sqrt{2\gamma}$ for any
fixed rational $\gamma>1$ (improving the initial constant $2\sqrt{2}$
whenever $1<\gamma<4$, and in particular giving $\sqrt{7/2}$ at
$\gamma=7/4$), and builds only occupied parts of the
hierarchy to reduce empty initialization to $O(n)$ and space to
$(n+m)\log^{O_\gamma(1)}(2n)$ in the current edge count $m$.
\end{remark}

\subsection{Overview and conventions}\label{sec:conventions}

The algorithm makes two decisions on different time scales. It chooses
which chords to omit when it builds a certificate, but must decide which
omissions are still safe as soon as a cut arrives.

Vertices are labelled $0,1,\ldots,n-1$ with $n\ge 2$, and the graph is
simple and undirected. Updates follow set semantics: inserting an
existing edge, deleting an absent edge, or inserting a self-loop is a
no-op. Connectivity queries accept equal vertices. All sequence
positions are zero-based. Put $L=\lceil\log_2(2n)\rceil$, so
$2^{L-1}=2^{\lceil\log_2 n\rceil}\ge n$ and $L<\log_2 n+2$. A machine
word holds $C_w L$ bits for a sufficiently large fixed constant $C_w$.
All tables and parameter calculations are uniform and self-contained,
invoking no prior dynamic connectivity data structure.

We separate the cost of repairing a certificate from that of replacing
the whole collection.
\begin{enumerate}
\item \textbf{Frozen rounds.} In one static round on $k$ chords along a
  frozen vertex order, at most $k/2$ chords are retained and the rest
  are omitted. Certifying walks are stored implicitly as a directed
  acyclic dependency graph with shared subpaths. Windowed deterministic
  balancing over packed incidence chunks bounds the number of walks
  affected by a single chord deletion or broken gap. The point of a
  window is to pay for an imperfect balance once per window, rather
  than once per step.
\item \textbf{Aligned versions.} Each version chains three frozen rounds
  on a snapshot of its parent's output, reducing chord count by at least
  a factor of eight initially and acting as an additive stream filter
  thereafter. A chord released by a damaged certificate enters later
  rounds as an insertion, which breaks no other certificate. Versions
  at different scales share a clock. Each catches up with its own log
  before a child can need its output, so no replay calls a descendant.
  Retired versions give back their storage incrementally.
\end{enumerate}

The update bound carries a large polylogarithmic factor whose degree
depends on $\gamma$; the construction is asymptotic.

\section{The ordered chord problem and frozen rounds}\label{sec:frozen}

Cutting a tree changes only a few adjacencies in the order of its tour.
We can exploit this without knowing in advance which tree edge will be
cut: it suffices to preserve crossings for every way of colouring the
pieces that the operation leaves intact.

The ordered problem maintains a linear order on the $n$ vertices together
with a set of \emph{chords} (distinct unordered edges, with no degree
restriction). Each \emph{elementary event} either inserts or deletes a
single chord, or partitions the current vertex order into at most a
fixed constant number of nonempty contiguous pieces and permutes those
pieces while preserving each piece's internal order. A partition counts
as an order event even when the permutation is the identity. We take
$16$ as an upper bound on the number of partition boundaries per event.

After each order event we require a subset of the currently present
chords satisfying the \emph{ordered crossing invariant}:
\begin{quote}
For every two-colouring of the vertices that is constant on each of the
just-permuted pieces, if any currently present chord has endpoints of
different colours, then some chord in the maintained subset also has
endpoints of different colours.
\end{quote}
The subset must always consist of actual current chords. We ask for the
crossing guarantee only at order events. At such an event the partition
and colouring are the same at every level, so a crossing in the first
set implies a crossing in the last.

\subsection{Stars, pivots, and closed walks}\label{sec:stars}

The walk in the introduction had two jobs: to use few gaps and to leave
a real chord available for the search. A star lets several walks use the
same real chord. We first count the gaps they use directly and then
account for the walks that inherit those gaps.

Fix a frozen linear order of the $n$ vertices, identifying each vertex
with its rank in $\{0,1,\ldots,n-1\}\subseteq [0,2^{L-1})$. A \emph{gap}
is the space between consecutive ranks $j$ and $j+1$
($0\le j\le n-2$). A \emph{jump} between ranks $x$ and $y$ traverses
the gaps of $[\min(x,y),\max(x,y))$, which is empty when $x=y$. An
intact jump forces equal colours at $x$ and $y$ whenever every gap it
traverses separates equal-coloured neighbours.

We first present the explicit construction for $\gamma=7/4$ and then
generalize to arbitrary fixed rational $\gamma>1$ in
Section~\ref{sec:explicit}. A jump created late can have few generations
of descendants. We can therefore afford more destination buckets at
later steps. This is why the field widths below grow with the step
index. Define
\[
  r=\min\left\{s\ge 1:\sum_{i=1}^{s}\lceil \gamma i\rceil\ge L\right\},
  \qquad p=4r.
\]
Partition the universe $[0,2^{L-1})$ of ranks recursively by successive
high-bit fields of widths
\[
  w_i=\max\bigl(\lceil\log_2(2p)\rceil,\lceil\gamma i\rceil\bigr)
  \qquad (i=1,2,\ldots),
\]
truncating the last field to the remaining bit length and stopping once
all $L-1$ bits are exhausted. Write $d_i=2^{w_i}$ for the branching
factor of step $i$ (using the actual truncated width at the last step).
There are at most $r$ steps, and only occupied trie nodes are
instantiated.

Orient each of the $k$ input chords by any fixed deterministic rule
(for instance from smaller rank to larger rank) to form an initial
virtual edge $(x,y)$ whose \emph{pivot} is that chord. Throughout step
$i$, every virtual edge sitting at a trie node has both endpoints inside
that node's rank interval, with its second coordinate $y$ called its
\emph{destination} and its first coordinate $x$ its \emph{source}. At
step $i$, the population of an occupied node determines which rule applies.
\begin{enumerate}
\item \textbf{Small node.} If the node holds at most $d_i p^2$ virtual
  edges, \emph{close} each virtual edge $(x,y)$ by adding a direct jump
  between $x$ and $y$. Its pivot chord is \emph{omitted}.
\item \textbf{Large node.} Otherwise, bucket the node's virtual edges by
  the child interval containing the destination $y$. Within each bucket,
  sort by source rank $x$ with deterministic tie-breaking, and partition
  into consecutive full groups of size $p$ plus an incomplete tail of
  size strictly less than $p$. Retain the pivots of all tail edges. In
  each full group, select one \emph{anchor} $(u,v)$ by the deterministic
  balancing rule of Section~\ref{sec:balancing} and retain its pivot.
  For each other member $(x,y)$ of the group, create a child virtual
  edge $(v,y)$ in the destination child node, inheriting the pivot of
  $(x,y)$. Record directed dependency arcs from both $(u,v)$ and
  $(x,y)$ to $(v,y)$, and attach the connecting jump between $x$ and $u$
  to $(v,y)$.
\item \textbf{Termination.} After the last field, close every remaining
  virtual edge. Its two endpoints occupy the same rank, so its direct
  jump is empty.
\end{enumerate}

The resulting dependency structure is a directed acyclic graph whose
vertices are the virtual edges created across all steps, with arcs from
both parents to each child and jump records attached to children and
closures. No orientation reversal of pieces is needed, and distinct
children always carry distinct pivots even when their endpoints
coincide.

\begin{lemma}[Retention, walk validity, and initial gap load]\label{lem:stars}
On $k\ge 0$ input chords with arbitrary vertex degrees:
\begin{enumerate}
\item At most $k/2$ pivots are retained, and every other input chord is
  omitted by a unique closure.
\item Conceptually expanding each virtual edge into a walk of original
  chords and jumps yields, for every closed virtual edge, a closed walk
  in which its omitted pivot appears exactly once and every other
  original chord on the walk is a retained pivot.
\item At step $i$, any fixed gap is traversed by at most $d_i p^2$
  direct-closure jumps or at most $d_i p$ child connecting jumps.
\end{enumerate}
\end{lemma}

\begin{proof}
Only tails and anchors contribute to (1). The case $k=0$ is vacuous.
At any large node of step $i$
holding $s>d_i p^2$ virtual edges, each of the at most $d_i$ buckets
contributes fewer than $p$ retained tail edges, and full groups
contribute at most $s/p$ retained anchors. Hence the number of retained
pivots at that node is strictly less than
\[
  d_i p + \frac{s}{p} < \frac{s}{p} + \frac{s}{p} = \frac{2s}{p}.
\]
Because the populations of occupied nodes at step $i$ sum to at most $k$
and there are at most $r$ steps, the total number of retained pivots is
at most $2rk/p = k/2$. Every input chord whose pivot is never retained
advances until it is closed once.

For (2), we track the one chord on each walk whose fate is undecided.
Initially the walk of $(x,y)$ is just its pivot chord from $x$ to $y$.
When a full group with anchor
$(u,v)$ and member $(x,y)$ produces the child $(v,y)$, form the child
walk by traversing the anchor walk backwards from $v$ to $u$, crossing
the connecting jump from $u$ to $x$, and traversing the member walk from
$x$ to $y$. Inductively, every undecided virtual edge's walk contains
its own pivot exactly once and all other original chords on the walk are
pivots already retained: at creation, the anchor pivot becomes retained
and the two parent pivots were distinct undecided chords. Closing a
virtual edge appends the direct jump between its endpoints, producing a
closed walk in which the omitted pivot appears once. Removing that
single occurrence certifies the omitted pivot via retained chords and
jumps; repeated appearances of supporting retained chords or jumps are
harmless, and walks are never expanded in storage.

For (3), it matters that we sort by source \emph{within} each
destination bucket. A fixed gap lies strictly inside the rank interval of at most
one node at step $i$. If that node is small, it produces at most
$d_i p^2$ direct closures. If it is large, each of its at most $d_i$
destination buckets is sorted by source rank $x$, so at most one
consecutive full group in each bucket can have members with sources on
both sides of the gap (even when arbitrarily many sources tie at the
same rank). That straddling group generates $p-1<p$ child jumps, giving
at most $d_i p$ child jumps crossing the gap across all buckets.
\end{proof}

By Lemma~\ref{lem:stars}(2), a deleted chord invalidates the closures
reachable from its initial virtual edge. A broken gap starts the same
search at each jump traversing it. The gap bound controls the number of
starting points, but says nothing yet about how far the search spreads.

\subsection{Windowed deterministic balancing on packed chunks}\label{sec:balancing}

An anchor may pass an old dependency to every other member of its
group. Counting how often each edge serves as an anchor would miss the
problem: many different anchors may all carry the same dependency.
We give the dependency a label and count hits on that label. To keep
the label sets small we remember ancestry only for a bounded time.

We partition the sequence of steps into consecutive \emph{windows} of
length
\[
  h=64\lceil\log_2(2L)\rceil,
\]
shortening the final window if fewer than $h$ steps remain. At the start
of each window, assign every active virtual edge a fresh distinct
\emph{label}. Whenever a new child virtual edge is created within a
window, give it a fresh label of its own and set its label set to the
deduplicated union of both parents' label sets together with its own
fresh label. Discard all labels and start afresh at the next window
boundary. Because a child has two parents and adds one fresh label, a
virtual edge at offset $j\in[0,h]$ inside a window holds at most
$2^{j+1}-1<2^{h+1}$ labels, which is polynomial in $L$.

The second constraint is arithmetic: one potential for a very frequent
label could have too many bits. At a step within a window, consider all full groups formed across all
large nodes at that step. For each label, list its incidences with
members of full groups in scan order and partition that list into
consecutive \emph{packed chunks}: every chunk for that label is filled
to capacity $8pL$ incidences, except possibly the final partial chunk
for that label. For each chunk $C$, maintain the rational potential
\[
  \Phi(C)
  = 2^{\#\text{hits already fixed in }C}
    \prod_{g\text{ unfixed}} \left(1 + \frac{t_{C,g}}{p}\right),
\]
where $t_{C,g}\in\{0,1,\ldots,p\}$ is the number of members of full
group $g$ belonging to chunk $C$, and a \emph{hit} in $C$ occurs when a
group chooses an anchor belonging to $C$. Process the full groups
sequentially in deterministic order; when processing group $g$, evaluate
the resulting sum of $\Phi(C)$ over all chunks incident to $g$ for each
of the $p$ candidate anchors in $g$, and select a candidate minimizing
that sum (breaking ties deterministically).

\begin{samepage}
\begin{lemma}[Deterministic chunk hit bound and window recurrence]\label{lem:balancing}
Under the packed-chunk deterministic anchor rule above:
\begin{enumerate}
\item Every chunk accumulates at most $16L$ anchor hits, and all
  potential updates at a step run in polynomial time and words in $L$
  per label incidence.
\item If a label appears on $c$ virtual edges entering a step, it
  appears on at most $3c+16pL$ virtual edges at the next step.
\item Writing $A=1+8pL$, any virtual edge born or active at step $i$
  reaches at most $A^2 2^{\gamma s}$ virtual edges on layer $i+s$ for
  every $s\ge 0$ (with $\gamma=7/4$).
\end{enumerate}
\end{lemma}

\end{samepage}
\begin{proof}
For (1), we bound the sum of the potentials, even though an individual
choice may increase some of them. Before we fix any group, each chunk $C$
has $\sum_g t_{C,g}\le 8pL$, so
\[
  \Phi_{\mathrm{init}}(C)
  = \prod_g \left(1+\frac{t_{C,g}}{p}\right)
  \le \exp\!\left(\frac{1}{p}\sum_g t_{C,g}\right)
  \le e^{8L} < 2^{12L},
\]
since $e < 11/4 < 2^{3/2}$. At most $(r+1)n^2$ distinct labels can exist
within a window (at most $n^2$ chords per layer across at most $r+1$
layers), and each label has at most $n^2$ incidences at one step. Because
each label's chunks are packed to capacity $8pL$ except possibly the
final partial chunk, each label produces at most $1 + n^2/(8pL)$ chunks,
so the total number of chunks at the step is at most
\[
  (r+1)\!\left(1+\frac{n^2}{8pL}\right)n^2 \le (2n)^4 \le 2^{4L}.
\]
Packing matters here: a bound on chunk size alone would not give this
$2^{4L}$ count by the same argument. Summing gives an initial total
potential strictly below $2^{4L}\cdot 2^{12L}=2^{16L}$.

When fixing group $g$, each chunk $C$ has its factor $(1+t_{C,g}/p)$
replaced by $2$ for the $t_{C,g}$ choices of anchor in $C\cap g$ and by
$1$ for the remaining $p-t_{C,g}$ choices in $g\setminus C$. Averaging
over the $p$ candidate anchors gives
\[
  \frac{t_{C,g}\cdot 2 + (p-t_{C,g})\cdot 1}{p}
  = 1 + \frac{t_{C,g}}{p},
\]
so the average of $\sum_C \Phi(C)$ over the $p$ candidates equals the
pre-choice sum. Choosing a minimizer therefore never increases
$\sum_C \Phi(C)$, keeping the final sum strictly below $2^{16L}$. Since
each chunk's final potential is $2^{\#\text{hits}}$, no chunk can have
more than $16L$ hits.

We need not compute the global sum. Only chunks incident to members of
$g$ change when evaluating $g$. Multiplying each chunk's potential by $p^{8pL}$ keeps
its value an exact integer bounded by $(2p)^{8pL}$, whose
bit length is $O(pL\log(2p))$, polynomial in $L$. Updating an incident
chunk replaces one factor $p+t_{C,g}$ by $p$ via exact integer division
and multiplies hit chunks by $2$, costing $\polylog n$ bit operations
and words per incidence. Summing over the incident chunks adds at most
the bit length of the chunk count to the required precision.

For (2), suppose a label appears on $c$ virtual edges entering the step.
Since its incidences in full groups are packed into chunks of capacity
$8pL$ (with at most one partial chunk), the label occupies at most
$\lceil c/(8pL)\rceil$ chunks. A nonanchor carrying the label passes it
to at most one child, the one inheriting its pivot. Each anchor hit passes
the label to at most $p-1$ children. By (1), each chunk receives at most
$16L$ anchor hits, so the label's population $c'$ on the next layer
satisfies
\[
  c'
  \le c + p\cdot 16L\left\lceil\frac{c}{8pL}\right\rceil
  \le c + 16pL\!\left(\frac{c}{8pL}+1\right)
  = 3c + 16pL.
\]

For (3), iterating $c_{t+1}\le 3c_t+16pL$ from $c_0=1$ within a single
window gives
\[
  c_t \le (1+8pL)\,3^t - 8pL \le A\,3^t,
\]
whether the starting virtual edge began the window or was created
mid-window. Because $3^8=6561<8192=2^{13}$, we have $3<2^{13/8}$. Also
$p=4r\le 4L$ gives $A=1+8pL\le 1+32L^2\le (2L)^8\le 2^{h/8}$. Hence over
any complete window of length $h$,
\[
  A\,3^h < 2^{h/8}\cdot 2^{13h/8} = 2^{7h/4} = 2^{\gamma h}.
\]
When labels are reset, we start a separate count from each reachable
edge and take the union. This multiplies the bounds for successive
windows, even if some descendants coincide. A span of $s$ steps contains at most two partial
endpoint windows (contributing at most $A^2$) and zero or more complete
windows whose factors $A$ are absorbed into $2^{\gamma h}$, yielding
$A^2 2^{\gamma s}$. Closed or retained edges only leave the process.
\end{proof}

\subsection{Explicit fault bound and extension to fixed rational \texorpdfstring{$\gamma>1$}{gamma > 1}}\label{sec:explicit}

The two bounds now offset one another. Later steps can create more
jumps through a fixed gap, but each such jump has fewer steps in which
to propagate. We also need to find these jumps without inspecting the
rest of the round.

\begin{proposition}[Frozen-round fault bound]\label{prop:frozen}
For $\gamma=7/4$ (and more generally for every fixed rational
$\gamma>1$ using the generalized balancing parameters below), set
\[
  D = 64(r+1)^2 p^3 A^2\,2^{\lceil \gamma r\rceil}.
\]
Then one frozen round on $k$ chords builds in $O((1+k)\polylog_\gamma n)$
time and words, retains at most $k/2$ chords, and for any single chord
deletion or single broken gap reaches at most $D$ distinct records
(virtual edges and closures) in the dependency DAG, enumerating and
marking them in $O(D\polylog_\gamma n)$ worst-case time. Moreover,
\[
  D \le 2^{\sqrt{2\gamma\log_2 n}}\log^{O_\gamma(1)}(2n).
\]
\end{proposition}

\begin{proof}
We count records rather than paths to them: a search stops at a record
already marked dead. To bound $D$ for $\gamma=7/4$, we group the starts
of the search by their step of creation. By Lemma~\ref{lem:stars}(3),
a single broken gap initiates at most $d_i p^2$ direct-closure or child
starts at step $i\in\{1,\ldots,r\}$. Each start at step $i$ lies on
layer $i$ (or closes immediately) and has at most $r-i$ remaining steps.
By Lemma~\ref{lem:balancing}(3), summing over all layers reached
(including closures at each layer), each start reaches at most
$2(r+1)A^2 2^{\gamma(r-i)}$ distinct records. By the field-width rule,
$w_i \le \max(\lceil\log_2(2p)\rceil,\lceil\gamma i\rceil)$, so
$d_i \le 4p\,2^{\lceil\gamma i\rceil}$ and hence
\[
  d_i\,2^{\gamma(r-i)} \le 4p\,2^{\gamma r + 1} \le 8p\,2^{\lceil\gamma r\rceil}.
\]
Summing $d_i p^2 \cdot 2(r+1)A^2 2^{\gamma(r-i)}$ over $i=1,\ldots,r$
yields at most $16r(r+1)p^3 A^2 2^{\lceil\gamma r\rceil} < D$ records.
A single deleted input chord has one start at layer $0$, reaching at
most $2(r+1)A^2 2^{\gamma r} < D$ records.

To locate jump records containing a broken gap without scanning, decompose
each jump interval $[\min(x,y),\max(x,y))$ into its maximal dyadic
subintervals (at most two per depth, $O(L)$ in total) and store pointers
to the jump's record in a sparse binary trie indexed by dyadic interval
codes. On a broken gap $g$, walking the $O(L)$ ancestors of $g$ in the
segment trie reports every jump containing $g$ once, after which a
depth-first traversal along outgoing arcs (at most $p$ per virtual edge)
marks each reached record permanently dead in $O(D\polylog n)$ time,
even if all reported jumps are already dead. The index costs only a
polylogarithmic factor per jump. At each step we sort the occupied
buckets and their members by integer keys, and scan each member's
label set. The label bound and the cost per incidence thus give the
claimed build time and space, including the empty round.

By minimality of $r$,
\[
  \frac{\gamma(r-1)r}{2} \le \sum_{i=1}^{r-1}\lceil\gamma i\rceil < L,
\]
so $\gamma r \le \sqrt{2\gamma L}+\gamma$. Since $L<\log_2 n+2$ and
$r,p,A$ are polynomial in $L$, taking binary logarithms gives
$\log_2 D \le \sqrt{2\gamma\log_2 n} + O_\gamma(\log(2L))$, proving
the claimed asymptotic bound.

\paragraph{Extension to any fixed rational $1<\gamma<7/4$.}
For $\gamma\ge 7/4$ the explicit construction already gives the required
bound. To approach the limiting exponent we need the multiplier in the
population recurrence to approach two. We can afford a larger additive
term because a full window absorbs it. For fixed rational
$1<\gamma<7/4$, choose a fixed rational
$\eta>0$ with $2+2\eta<2^\gamma$. Replace the hit factor $2$ in
Section~\ref{sec:balancing} by $1+\delta$ for a sufficiently small fixed
positive rational $\delta$, and choose fixed positive integers $M\ge 8$
and $J$ satisfying
\[
  \frac{4\ln 2 + M\delta}{\ln(1+\delta)} < J < (1+2\eta)M.
\]
Such integers exist because $\delta/\ln(1+\delta)\to 1$ as $\delta\to 0$
and $M$ may be chosen large enough to absorb $4\ln 2/\ln(1+\delta)$;
the inequality can be verified uniformly with rational upper bounds on
the exponential series.

As in Section~\ref{sec:balancing}, for each label at a step, partition
its full-group incidences in scan order into consecutive \emph{packed
chunks}, each filled to capacity $MpL$ incidences except possibly the
final partial chunk for that label. Maintain for each chunk $C$ the
rational potential
\[
  \Phi_\delta(C)
  = (1+\delta)^{\#\text{hits fixed in }C}
    \prod_{g\text{ unfixed}}\left(1 + \frac{\delta\,t_{C,g}}{p}\right).
\]
Initially $\Phi_\delta(C)\le \exp(M\delta L)$. Because chunks are packed
to capacity $MpL\ge 8pL$ except possibly the final partial chunk per
label, the total number of chunks at the step is again at most
$(r+1)(1+n^2/(MpL))n^2 \le 2^{4L}$. Hence the initial sum of potentials
is at most $2^{4L}\exp(M\delta L) < (1+\delta)^{JL}$. For each group
$g$, averaging over the $p$ candidate anchors yields
$(t_{C,g}(1+\delta)+(p-t_{C,g})\cdot 1)/p = 1+\delta t_{C,g}/p$, so
deterministic minimization keeps the final sum below $(1+\delta)^{JL}$
and forces at most $JL$ hits per chunk.

Because each label on $c$ edges occupies at most $\lceil c/(MpL)\rceil$
packed chunks, its population on the next layer obeys
\[
  c' \le c + p\cdot JL\left\lceil\frac{c}{MpL}\right\rceil
     \le \left(1+\frac{J}{M}\right)c + JpL.
\]
Put $\alpha=1+J/M < 2+2\eta < 2^\gamma$ and $A=1+JpL$. Since $J/M>1$,
iterating $c_{t+1}\le \alpha c_t + JpL$ from $c_0=1$ gives
$c_t \le A\,\alpha^t$. Choose the window length $h$ as a sufficiently
large fixed constant multiple of $\lceil\log_2(2L)\rceil$ so that
$h(\gamma - \log_2 \alpha)\ge \log_2 A$. Then $A\alpha^h \le 2^{\gamma h}$,
label set sizes $2^{h+1}$ remain polynomial in $L$, and all rational
potential denominators have polynomial bit length in $L$. With these
constants fixed, the preceding sum over steps gives
$D=64(r+1)^2 p^3 A^2 2^{\lceil\gamma r\rceil}
\le 2^{\sqrt{2\gamma\log_2 n}}\log^{O_\gamma(1)}(2n)$.
\end{proof}

\section{Versions as additive stream filters}\label{sec:filter}

What happens when a broken gap releases a chord that an earlier round
had hidden? The next round has never relied on that chord while it was
hidden. It can simply pass the chord on. This asymmetry between
insertions and deletions is what keeps the cost additive.

A \emph{version} applies three frozen rounds in sequence to a frozen
snapshot of its input chord set and vertex order: round $1$ runs on the
snapshot, round $2$ runs on the chords retained by round $1$, and round
$3$ runs on the chords retained by round $2$. By Lemma~\ref{lem:stars}(1),
the initial output size is at most $k/8$, where $k$ is the snapshot
size. The version maintains its current output set in an enumerable
ordered dictionary.

Once live, each round processes incoming chord deltas and order events
by the following rules:
\begin{itemize}
\item \textbf{Chord insertion.} A newly inserted chord passes straight
  through to the round's output without creating any frozen certificate.
  In particular, a deleted and later reinserted chord never revives a
  dead certificate.
\item \textbf{Chord deletion.} If the deleted chord exists in the
  round's frozen input dictionary, mark its initial virtual edge and all
  forward-reachable records permanently dead. For every \emph{other}
  still-omitted pivot whose closure dies, release that pivot into the
  round's output (as an insertion into the next round). If the deleted
  chord was itself still omitted, cancel its omission (producing no
  output deletion); otherwise remove it from the round's output.
\item \textbf{Order event.} For every frozen gap newly cut by the
  partition event (and not already cut earlier), kill all jump records
  traversing that gap and all forward-reachable records, releasing every
  newly uncertified still-omitted pivot into the round's output. Once a
  frozen gap is cut, it remains broken forever even if the separated
  pieces later become adjacent again.
\end{itemize}
When an event contains both deletions/gaps and insertions, handle the
deletion first, then the broken-gap invalidations, and finally the new
insertions (including releases from earlier rounds).

To translate current-order partition events into broken frozen gaps
without maintaining a persistent copy of the full Euler tour, each
version keeps one balanced \emph{piece map}: a sequence of intervals of
the snapshot order, initialized to the single interval $[0,n)$ and
augmented with subtree lengths. On an order event with piece lengths
$(s_1,\ldots,s_c)$ and permutation $\pi$, split the piece map at the
current prefix lengths, record the frozen gap index whenever a split
cuts strictly inside a leaf interval (splitting at an existing seam
reports nothing), and concatenate the pieces in order $\pi$ without ever
coalescing adjacent intervals. Because at most $16$ boundaries are cut
per event, each order event performs $O(1)$ splits and joins and
reports at most $16$ newly broken frozen gaps. Moreover, querying
current rank $j$ in the piece map returns the corresponding snapshot
rank in $O(\log n)$ time.

\begin{lemma}[Correctness and additive release propagation]\label{lem:filter}
For every live version:
\begin{enumerate}
\item The version's output is a subset of its current input chords, and
  whenever a partition event occurs, if some current input chord crosses
  a two-colouring constant on each piece, then some output chord also
  crosses that two-colouring.
\item Across any chain of $q$ live rounds (belonging to one or more
  nested versions), a single elementary event produces at most $1$
  chord deletion and at most $1+17qD$ chord insertions in any stream.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), fix the partition and a colouring constant on its pieces.
A live round outputs its current input minus the pivots whose omissions
survive. Consider the closure of such a pivot at the partition event.
Every jump on its expanded walk uses only frozen gaps
that have never been cut since the snapshot, including at the current
event. Because the piece map never coalesces separated intervals, every
adjacent pair along an intact jump remains adjacent in its original
orientation inside a single piece of the current partition, so both
endpoints of every surviving jump receive the same colour. Moreover, all
supporting retained chords on the closed walk are still present in the
round's output: deleting one would have killed the closure. If no output
chord crosses, removing the single occurrence of the omitted pivot from
its walk leaves a route of constant colour between its endpoints. Hence
no input chord crosses. Applying this
implication backwards from round $3$ to round $1$ establishes (1);
newly constructed versions require no historical agreement with older
ones.

For (2), a round can suppress an input deletion but cannot create
another. A released pivot reaches later rounds only as an ordinary
insertion, so we never charge a release as a further fault. One round
processes at most one input deletion and at
most $16$ broken frozen gaps, releasing at most $(1+16)D=17D$ omitted
pivots by Proposition~\ref{prop:frozen}. Summing additively over $q$
rounds yields at most $1$ deletion and $1+17qD$ insertions.
\end{proof}

\section{Aligned deadlines, incremental snapshots, and current-edge space}\label{sec:schedule}

An old version may have passed through so many insertions that it no
longer shrinks its input. We build its successor while the old version
is still in service. The delicate point is which parent the successor
reads: changing parents during a build could replace the entire input
in one tick.

We measure time by integer ticks $x=0,1,2,\ldots$, one per elementary
event, where state $x$ precedes event $x$. Define the per-stream event
cap
\[
  B = 2 + 100(L+1)D.
\]
Choose scale periods $P$ descending by factors of $4$ from $P_{\max}$
down to $1$, where $P_{\max}$ is the maximum of the smallest power of
$4$ satisfying $32 P_{\max} B \ge n^2$ (at least $1$) and the largest
power of $4$ not exceeding $n$. Including powers of $4$ up to $n$
ensures that small periods exist even when $B$ alone exceeds $n^2$.
Since $4^L\ge n^2$, there are at most $L+1$ scales, so any chain of
versions has at most $3(L+1)$ rounds. By Lemma~\ref{lem:filter}(2),
every stream changes by at most $2 + 51(L+1)D \le B$ chords per tick.
Assign scale $P$ an input capacity $K=32PB$ and an output capacity
$8PB$.

We choose the parent by the interval in which a version will answer,
not by the time at which it is born. For each aligned interval
$[t,t+P)$ where $t$ is a nonnegative multiple
of $P$, assign one version $V(P,t)$. Its \emph{parent} is the version
$V(4P,u)$ assigned to the unique containing interval $[u,u+4P)\supseteq
[t,t+P)$ (with $u=t-(t\bmod 4P)$), or the raw chord set at the top scale
$P_{\max}$. Table~\ref{tab:lifecycle} specifies the $4P$-tick lifecycle
of $V(P,t)$.

\begin{table}[htbp]
\centering
\caption{Aligned $4P$-tick lifecycle of version $V(P,t)$ at scale $P$.}
\label{tab:lifecycle}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Time interval & Work performed by $V(P,t)$ \\
\midrule
$t-3P$ & Born; freeze logical snapshot of parent output and vertex order. \\
$[t-3P,t-2P)$ & Build three frozen rounds incrementally; log parent deltas and broken gaps. \\
$[t-2P,t-P)$ & Continue logging; replay two logged entries per tick in chronological order. \\
$[t-P,t+P)$ & Live service; apply each parent event immediately. \\
$[t,t+P)$ & Eligible for the answering chain (retires at end of tick $t+P-1$). \\
\bottomrule
\end{tabular}
\end{table}

At each tick $x$, process all births scheduled at $x$ before applying
event $x$, then advance scales from largest $P_{\max}$ down to $1$,
answer any replacement scan from the bottom version assigned to $x$, and
finally retire versions whose last assigned tick is $x$. The log and
replay counts below describe the logical schedule: an identity filter
aliases its live parent and need not materialize its log. Ticks before
time zero carry empty events.

\begin{lemma}[Parent containment, nonrecursive replay, and capacity]\label{lem:schedule}
Under the aligned schedule of Table~\ref{tab:lifecycle}:
\begin{enumerate}
\item For every child $V(P,t)$ with parent $V(4P,u)$, we have
  $u-4P\le t-3P$ and $t+P\le u+4P$; hence the parent is live throughout
  the child's entire $4P$-tick lifetime.
\item Replay begins at $t-2P$ with exactly $P$ logged entries, appends
  $1$ and consumes $2$ entries on each of the $P$ ticks in $[t-2P,t-P)$,
  finishes with an empty backlog at $t-P$, and makes no recursive calls
  to descendants.
\item Choosing $V(P,t)$ to be an \emph{identity filter} (forwarding its
  live parent's output directly) whenever its birth input size $k$
  satisfies $k<P$ (for $P\le n$) or $k\le 4PB$ (for $P>n$) maintains
  input size at most $K=32PB$ and output size at most $8PB$ at every
  scale and tick, including during replay.
\end{enumerate}
\end{lemma}

\begin{proof}
For (1), the extreme cases are the first and last children in a parent
interval. Since $u=t-(t\bmod 4P)$, we have $u\le t\le u+3P$. At the
left endpoint, $u-4P \le t-3P$: the parent enters live service at
$u-4P$, no later than the child's birth at $t-3P$. At the right endpoint,
$t+P \le u+4P$: the parent stays live through $u+4P-1$, covering the
child's last tick $t+P-1$.

For (2), during $[t-3P,t-2P)$ the version logs one entry per tick,
building a backlog of $P$ entries. On tick $j\in\{0,\ldots,P-1\}$ of
replay, the backlog after appending the new entry is $P-j+1\ge 2$, and after
consuming two entries is $P-j-1$, reaching $0$ at $j=P-1$. Each logged
entry stores the parent chord delta and the already-translated broken
frozen gaps from $V(P,t)$'s real-time piece map; replaying applies these
entries strictly to $V(P,t)$'s own three rounds, never advancing
descendants.

For (3), at the top scale $P_{\max}$, $32 P_{\max} B\ge n^2$ bounds the
raw chord set. Inductively, at scale $P$, the parent at scale $4P$ has
output capacity $8(4P)B=32PB=K$, bounding $k\le K$. If $V(P,t)$ is an
identity filter, then $k\le 4PB=K/8$ in both cases ($P\le n$ uses
$P\le 4PB$); if $V(P,t)$ is real, its three frozen rounds yield initial
output size at most $k/8\le 4PB$. Across its $4P$ ticks of life, the
output stream sees at most $4PB$ additions, including releases. Its
size at the end of every prefix, including a replay prefix, is therefore
at most $4PB+4PB=8PB$.
\end{proof}

Versions born at negative times have empty history and are initialized
as identity filters, requiring only $O(1)$ descriptors per scale. To
avoid unbounded timestamps, maintain the clock modulo $16 P_{\max}$ and
compute aligned starts and ages modulo $16 P_{\max}$. At most four
versions exist simultaneously per scale. At tick $x$, the bottom version
$V(1,x)$ sits at the foot of a live chain of assigned versions reaching
the raw input, and its output has size at most $8B$, which is scanned
directly on a tree deletion.

\subsection{Incremental snapshot construction without a freeze-time scan}\label{sec:snapshot}

When a non-identity version $V(P,t)$ is born at time $t-3P$, copying its
parent's output dictionary in a single tick would violate the worst-case
update bound. Instead, $V(P,t)$ records the birth count $k$ and
maintains during $[t-3P,t-2P)$ a private \emph{first-change dictionary}
storing the first modification to each key in the parent's output since
birth: a first deletion records original presence (\texttt{true}), a
first insertion records original absence (\texttt{false}), and later
changes to that key leave its saved bit untouched.

\begin{samepage}
\begin{lemma}[Incremental snapshot and build quota]\label{lem:snapshot}
At every tick during $[t-3P,t-2P)$, every key present at birth belongs
to the union of the current parent output dictionary and the private
first-change dictionary, with its original presence bit given by the
first-change entry if present and by the current parent dictionary
otherwise. Enumerating this union with a strictly increasing cursor
examines at most $k+\min(PB,\binom{n}{2})$ keys, obtains exact snapshot
endpoint ranks by translating current tour ranks through $V(P,t)$'s
real-time piece map, and completes all three frozen rounds within $P$
ticks at worst-case cost $O(B\polylog_\gamma n)$ per tick.
\end{lemma}

\end{samepage}
\begin{proof}
The danger is that a key might disappear just before the cursor reaches
it. A birth key stays in the parent dictionary until its first deletion,
at which point it acquires a permanent \texttt{true} entry. A key absent
at birth can enter only by insertion and then acquires a permanent
\texttt{false} entry. Reinserting or deleting either kind of key cannot
change the saved bit. Thus no birth key can disappear from the union,
and any new key that appears behind the cursor can be ignored.

The cursor moves to the smaller of the two strict successors, taking a
common successor just once. Every visited key is either
one of the $k$ birth keys or one of the at most $\min(PB,\binom{n}{2})$
keys inserted during the $P$-tick build phase.

Whenever an enumerated birth key $(u,v)$ is read between updates (after
the version's piece map has already processed the current tick's order
event), reading the current Euler-tour ranks of $u$ and $v$ and passing
them through the piece map recovers their exact snapshot ranks at birth
without any persistent tour.

We count work in units at which the builder can pause. Each unit costs
$\polylog_\gamma n$ and belongs to one of the following scans: snapshot
enumeration, each layer's
node counting, bucketing/closure, full-group construction, packed-chunk
balancing and child propagation across the three rounds, and final
output insertion. Let $s\le r$ be the number of actual fields. Each of
the three rounds performs at most $k$ initial edge creations, four scans
of at most $k$ edges per field plus one field transition, and at most
$k$ terminal closures. Only the final retained set is inserted into the
version's output dictionary, at a cost of at most $k$ further units.
Consequently, advancing the suspendable builder by a quota of
\[
  Q_{\mathrm{build}}
  = \left\lceil
      \frac{\min(PB,\binom{n}{2}) + (8+12s)k + 3s + 2}{P}
    \right\rceil
\]
units per tick guarantees completion within $P$ ticks (including the
final termination check). Since $k\le 32PB$, we have
$Q_{\mathrm{build}}=O(sB)=O(B\polylog n)$. Logging together with either
one build quota or a pair of local replays costs
$O(B\polylog_\gamma n)$.
Summing across all at most $L+1$ scales and at most four active versions
per scale preserves $O(B\polylog_\gamma n) =
2^{\sqrt{2\gamma\log_2 n}}\log^{O_\gamma(1)}(2n)$ worst-case time per
tick.
\end{proof}

\subsection{Current-edge space and paced reclamation}\label{sec:space}

Reserving the full capacity $K=32PB$ even at small scales $P\le n$
would charge a sparse graph an extra $B$ words or more. To avoid this
additive $B$ term, we count insertions over the lifetime of one version.
Many may arrive together, but only one deletion can offset them in any tick.

\begin{lemma}[Current-edge space and reclamation]\label{lem:space}
At every tick, the total number of initialized words across all live and
draining arenas, scale descriptors, and the Euler tour is
$(n+m)\log^{O_\gamma(1)}(2n)$, where $m$ is the current number of edges.
Retiring arenas are reclaimed incrementally within the worst-case update
budget without pointer traversal through dead records.
\end{lemma}

\begin{proof}
Fix the tick at which we measure space. A non-identity version $V(P,t)$
may still be in its $4P$-tick life or in its subsequent $P$-tick drain.
Write $m'$ for the number of raw chords at the observed tick, not at
the version's birth.

\emph{Large periods ($P>n$).}
Here the birth test pays for the full capacity. Since $V(P,t)$ was
born non-identity, its parent's output at birth
exceeded $4PB$ chords; since every stream is a subset of raw chords, the
graph held strictly more than $4PB$ raw chords at birth. Across at most
$5P$ subsequent ticks (four periods of life plus one period of drain),
at most $5P$ raw chords can be deleted, so
\[
  m' > 4PB - 5P = (4B-5)P \ge \frac{3}{2}PB
\]
(since $B\ge 2$ implies $4B-5\ge \tfrac{3}{2}B$). Hence its entire
capacity $K=32PB$ satisfies $K < \frac{64}{3}m' = O(m')$, so its arena
uses $O((m'+1)\polylog_\gamma n)$ words throughout its life and drain.

\emph{Small periods ($P\le n$).}
Here we charge only the storage actually initialized. Throughout the
elapsed part of $V(P,t)$'s life and drain (at most $5P$
ticks), the raw chord count was at most $m'+5P$, bounding both its birth
input size $k\le m'+5P$ and the size of every stream at every elapsed
tick. Along any uninterrupted parent stream (or any chronological prefix
reached by local replay), the net size change satisfies
$\#\text{insertions} - \#\text{deletions} = |S_{\mathrm{final}}| -
|S_{\mathrm{initial}}|$. Because each elementary event generates at most
one deletion in any stream (Lemma~\ref{lem:filter}(2)), there are at
most $4P$ deletions during the version's life, and therefore at most
$m'+5P+4P=m'+9P$ insertions. Thus the log, first-change dictionary,
enumerated snapshot, frozen rounds, output edits, dead records, and
piece-map nodes (at most $4P$ order events, each adding $\polylog n$
nodes) together initialize only
\[
  O\bigl((m'+P+1)\polylog_\gamma n\bigr)
  = O\bigl((m+n)\polylog_\gamma n\bigr)
\]
words. No memory is allocated for unused portions of a time quota, and
identity versions allocate no private arena.

There are at most four active versions and one draining arena per
scale across at most $L+1$ scales. The direct Euler tour and the keys
of the root dictionaries occupy $O(n+m)$ words. Charging a further
logarithmic number of trie nodes per key gives a total, including the
arenas, of $(n+m)\log^{O_\gamma(1)}(2n)$ words.

Each non-identity version allocates monotonically from a private arena
prefix. At the end of tick $t+P-1$, no version that survives retirement
can refer to the retiring version: every descendant retires by the same
deadline (Lemma~\ref{lem:schedule}(1)). If its arena initialized $S$ words, the
scale releases $\lceil S/P\rceil$ words per tick over the next $P$
ticks, finishing strictly before the next version at that scale retires.
Since $S=O(PB\polylog_\gamma n)$, releasing $\lceil S/P\rceil =
O(B\polylog_\gamma n)$ words fits within the update budget. To realize a
packed RAM address prefix without leaving unfreed gaps, assign each
virtual word a polynomially bounded integer name and map live names to
packed physical slots via a binary trie whose nodes are allocated by
appending and freed by relocating the last node into the vacated slot
(updating only its parent and at most two child back-pointers, and
trimming empty suffix paths). External references store names rather
than physical addresses, adding only an $O(\log n)$ overhead to
auxiliary structures while leaving the query tour in direct $O(n)$
storage.
\end{proof}

\section{Euler tours, updates, and elementary implementations}\label{sec:tour}

It remains to connect the ordered problem to a forest cut. A vertex
can occur many times on an Euler tour, whereas the certificate order
must contain it only once. We distinguish one occurrence permanently,
so cutting or joining circuits moves whole pieces of the order.

We maintain one linearized Euler circuit per spanning tree using each tree
edge once in each direction (two directed \emph{arc tokens}), one
\emph{loop marker} per vertex, and one \emph{end delimiter} terminating
each circuit. Concatenate all circuits into a single sequence stored in
an implicit height-balanced binary tree whose nodes carry parent
pointers and subtree totals of tokens, markers, and delimiters, with
direct handles to the $n$ vertex loop markers and a root trie mapping
each tree edge to its pair of arc handles. The vertex order of
Section~\ref{sec:frozen} is the subsequence of loop markers.

\paragraph{Queries and forest edits.}
Two vertices $u,v$ belong to the same spanning tree if and only if their
loop markers are preceded by the same number of delimiters. Walking
upward from the two handles computes both prefix delimiter counts in
$O(\log n)$ worst-case time without advancing the clock.

To \emph{link} two distinct trees along edge $(u,v)$, extract both
circuits, rotate each to start at the designated endpoint's loop marker,
and append the merged circuit (first rotated circuit, forward arc,
second rotated circuit, return arc, single delimiter) at the end. To
\emph{cut} a tree edge $e$, locate its two arc tokens at positions
$a<b$ inside its circuit $[\mathrm{lo},\mathrm{hi}]$ and remove them;
the segment strictly between $a$ and $b$ forms one component's Euler
circuit, and the suffix after $b$ concatenated with the prefix before
$a$ forms the other's (each containing at least one marker). Append both
new circuits with their own delimiters.

Projecting each unchanged sublist of a link or cut to its marker count
and suppressing zero-marker pieces yields a permutation of contiguous
marker pieces: a link creates at most three unaffected ranges and two
parts per circuit, while a cut creates at most two unaffected ranges and
three parts of the split circuit, staying well within the $16$-boundary
allowance. On a cut, colour the markers of the circuit strictly between
$a$ and $b$ black and all remaining markers white; this two-colouring is
constant on every permuted piece.

\paragraph{Finding a replacement after a cut.}
An insertion between distinct trees performs one link event (one forest
change); an insertion within a tree inserts a raw chord (zero forest
changes). Deleting a chord performs one raw chord deletion (zero forest
changes). Deleting a tree edge performs one cut event and scans the at
most $8B$ output edges of the bottom answering version $V(1,x)$ for an
edge whose endpoints lie in different components; if a replacement chord
$k$ is found, the algorithm deletes $k$ from the raw chords and links
with $k$ (two forest changes, three elementary events total). Because
all preexisting chords were internal to old trees, every crossing chord
joins the two split components, and by Lemma~\ref{lem:filter}(1) the
scan finds a replacement whenever one exists. Thus the spanning forest
invariant and the two-edge-change recourse bound hold inductively, with
at most three ticks per graph update.

\paragraph{Word-RAM implementation.}
Only the tour itself lies on the query path. The auxiliary dictionaries
and piece maps can afford additional logarithmic factors on updates.
\begin{itemize}
\item \emph{Ordered dictionaries.} Represent polynomially bounded integer
  keys in a fixed-depth binary trie storing occupied paths only. Lookup,
  insertion, and deletion walk one path; successor finds the deepest
  right alternative after a zero turn and descends leftmost; ordered
  traversal walks occupied nodes in linear time.
\item \emph{Height-balanced sequence trees.} Leaves have height $0$ and
  every internal node has two children whose heights differ by at most
  $1$, so height $j\ge 2$ implies at least $2^{j/2}$ leaves and total
  height is $O(\log n)$. To join trees $X$ and $Y$ when
  $h(X)>h(Y)+1$, descend the right spine of $X$ until heights differ by
  at most $1$ and rebalance on return: if the left child has height $a$
  and the newly joined right child has height $a+2$ with grandchild
  heights $(b,c)$, then either $c\ge b$ (so $c=a+1$, $b\in\{a,a+1\}$),
  in which case grouping the left child with the inner grandchild gives
  a balanced tree of height $a+2$ or $a+3$, or $b=a+1,c=a$, in
  which case splitting the inner grandchild (whose children have heights
  in $\{a-1,a\}$) across the left child and outer grandchild yields
  height $a+2$. The reflected rule handles $h(Y)>h(X)+1$. Splitting by
  prefix token rank uses one descent and joins along the path in
  $O(\log^2 n)$ time, avoiding zero-marker ambiguity; in piece maps,
  splitting inside a leaf interval produces two leaves and reports the
  cut gap.
\item \emph{Initialization and fixed-limb arithmetic.} Recursively
  building the balanced initial tour of $n$ singleton circuits takes
  $O(n)$ time and $\le 4n$ tokens in a recycled direct pool. Fixed-limb
  integer operations for chunk potentials use standard carry, shift,
  comparison, and schoolbook loops of polynomial bit length in $L$.
  Computing all scale parameters takes $\polylog_\gamma n = O(n)$ time,
  giving $O(n)$ empty initialization overall.
\end{itemize}
The tour supplies the order events and answers queries directly.
Lemmas~\ref{lem:stars}--\ref{lem:space} turn the single-fault cost of
Proposition~\ref{prop:frozen} into a worst-case tick bound, including
rebuilding and reclamation. The constant number of ticks per update
then proves Theorem~\ref{thm:main}.

\section{Optional one-path sparse edge routing}\label{sec:routing}

Theorem~\ref{thm:main} does not need a sparsification tree. To obtain
the classical tree interface (cf.~\cite{egin}), we can route each update
along one path in a static binary edge trie. Two issues arise. A sparse
subtree cannot afford a tour of the entire vertex set, and replacing
an edge in a child must not trigger two successive replacements in its
parent.

\subsection{Compact nonroot solvers}\label{sec:compact}

The root answers queries, so only the root needs direct access to every
vertex. Consider a nonroot solver maintaining $a$ current input edges on the
same vertex universe $\{0,\ldots,n-1\}$. We achieve
$(a+1)\polylog_\gamma n$ space and $\polylog_\gamma n$ empty
initialization by two modifications:
\begin{enumerate}
\item \textbf{Uniform identity threshold.} At \emph{every} scale period
  $P$ (both $P\le n$ and $P>n$), make a newly born version an identity
  filter whenever its birth input size satisfies $k\le 6P$. Because
  $6P\le 4PB$, the capacity proof of Lemma~\ref{lem:schedule}(3) still
  holds. Moreover, for any non-identity version, the local raw chord
  count during its life and drain satisfies $m'_{\mathrm{local}} >
  6P - 5P = P$, so the finer space bound of Lemma~\ref{lem:space}
  charges both $P$ and $k$ to $m'_{\mathrm{local}}$, yielding
  $O((a+1)\polylog_\gamma n)$ words at all scales. When $a$ drops to
  $0$, every version is an identity and no arena remains to drain. The
  solver's local clock advances only when it receives an update.
\item \textbf{Implicit isolated-vertex prefix.} Maintain isolated
  vertices implicitly in increasing label order as a prefix of the
  vertex order, and store in the explicit tour suffix only vertices
  belonging to nonsingleton trees (plus at most two transient singleton
  circuits during an edit), of size $O(1+a)$. Keep explicit marker
  handles in a trie and count explicit labels by binary prefix in a
  second sparse trie, dropping zero counts. For an implicit vertex $u$,
  the number of explicit labels below $u$ equals the sum of left-sibling
  counts on right turns of its search path, giving its exact zero-based
  implicit rank in $O(\log^2 n)$ time; an explicit suffix marker's rank
  is its suffix rank plus the number of implicit vertices. Before a
  link, activate any needed implicit endpoints one at a time by moving
  each singleton to the suffix end (a single contiguous-range order
  event); after a cut with no replacement, return any newly isolated
  endpoint singleton to the implicit prefix by the reverse move. All
  emitted actions remain legal elementary events within the
  $16$-boundary bound, at most three ticks per edge update, and the
  explicit tour uses $O(1+a)$ logical words before the allocator's
  logarithmic overhead.
\end{enumerate}

\subsection{Static edge trie and one-path interface}\label{sec:trie-route}

The routing tree is fixed by the edge names, even as its occupied
subtrees change. We use a binary trie on the $\lceil\log_2(n^2)\rceil$ bits of edge
keys $\min(u,v)n+\max(u,v)$. A present leaf represents that edge; empty
subtrees store no records, while the root is always kept (using the full
direct solver of Theorem~\ref{thm:main} so queries take $O(\log n)$
time). Each internal node runs a compact solver on the disjoint union of
its two children's spanning forests (at most $2(n-1)$ input edges).
Inductively, each node's forest spans all descendant edges of its
subtree.

An edge update visits only the single root-to-leaf path of its key,
allocating empty compact solvers on descent if needed and disposing of
empty nonroot solvers on ascent in $\polylog_\gamma n$ time. At each
node on the path, if the updated child returns a delta containing both a
deletion and an insertion, process the deletion strictly before the
insertion.

\begin{proposition}[One-path routing guarantee]\label{prop:routing}
Every link along the updated root-to-leaf path transmits at most one
deletion and at most one insertion per graph update, with no temporary
second replacement. The routed structure preserves the update exponent
$2^{\sqrt{2\gamma\log_2 n}}\log^{O_\gamma(1)}(2n)$, $O(\log n)$ query
time, $O(n)$ empty initialization, at most two root forest changes per
update, and $(n+m)\log^{O_\gamma(1)}(2n)$ current-edge words.
\end{proposition}

\begin{proof}
Counting the changes alone would not suffice for induction. We prove
that each node emits at most one deletion and one insertion and that,
when it emits both, the inserted edge's endpoints were connected in
that node's \emph{old} forest. A leaf emits only its own insertion or
deletion, so the extra condition is vacuous there.

At an internal node, a lone insertion can only link its own edge, and a
lone deletion can remove only that edge and add at most one previously
present replacement chord (whose endpoints were already connected before
the cut). Suppose the updated child emits both a deletion $e^-$ and an
insertion $e^+$. By the inductive hypothesis, the endpoints of $e^+$
were already connected in the child's old forest, hence in the parent's
old forest. Apply $e^-$ to the parent first. If deleting $e^-$ leaves the
parent's component partition unchanged (either because $e^-$ was a chord
or because the parent found a replacement edge), then the endpoints of
$e^+$ remain connected, so applying $e^+$ cannot link in the parent; the
parent emits at most its deletion-step delta, which satisfies the
old-connectivity invariant. If deleting $e^-$ splits the parent's forest
with no replacement, the deletion emits only $(e^-,\text{none})$, and
applying $e^+$ may then link once to emit $(e^-,e^+)$, whose endpoints
were connected before the update by the child's inductive hypothesis.

The trie has depth $O(\log n)$ and no rotations, so the path multiplies
the update cost by only $O(L)$. At each depth, nonempty nodes have
disjoint leaf ranges, so both the number of nonempty nodes and the sum
of their input forest sizes are bounded by $m$ (or $m+1$ mid-update).
Summing $(a+1)\polylog_\gamma n$ across all depths plus the root gives
$(n+m)\log^{O_\gamma(1)}(2n)$ current-edge words.
\end{proof}

\section{Restricted lower bounds and schedule tradeoffs}\label{sec:obstruction}

One cut can invalidate many certificates even when the rebuild schedule
never duplicates work. Conversely, a schedule that forwards every tick
to independent copies can be expensive even with cheap repairs. We
separate these two costs. Neither argument gives a lower bound for
unrestricted dynamic connectivity.

\subsection{Sharp \texorpdfstring{$\sqrt{2}$}{sqrt(2)} leading constant for prefix-respecting pairing}\label{sec:pairing-lb}

Let $n=2^\ell$. The input is an ordered path with a matching of chords,
and the fault cuts a single gap. The restriction concerns the information
available when an anchor is chosen: the rule sees the current destination
prefix but not how the corresponding bucket will split later. The rules
below specify the class of static pairing rounds we consider, using the
terminology of Section~\ref{sec:stars}.
\begin{itemize}
\item Partition destinations by successive fixed prefix fields with
  power-of-two fanouts $d_1,\ldots,d_s$ satisfying
  $\prod_{i=1}^s d_i = n$, a group size $4s\le p\le (\ell+1)^C$ for a
  constant $C$, and $d_i\ge 2p$ for every field except possibly the
  truncated last.
\item Orient each chord from left to right and apply the large-node star
  rule, incomplete tails, closure threshold $d_i p^2$, pivot
  continuation, and final closures of Section~\ref{sec:stars}. The
  anchor and tie-breaking rules may inspect earlier choices in the round,
  the current source order with ties, input names given by original
  source order, group structure, and the destination prefixes exposed
  through the current step, but not unused destination suffixes, numeric
  distances, external history, or future destination orderings. (In
  particular, the deterministic balancing rule of
  Section~\ref{sec:balancing} lies in this class.)
\item On the first fault cutting one gap, explicitly restore every
  omitted pivot whose expanded certificate walk traverses that gap
  (counting each distinct restored pivot once).
\end{itemize}

\begin{theorem}[Restricted pairing lower bound]\label{thm:pairing-lb}
For every rule in the prefix-respecting pairing class above and all
sufficiently large $\ell$, there exist a matching on $n=2^\ell$ vertices
and a single gap whose cut forces at least
\[
  2^{\sqrt{2\ell}-O_C(\log(2\ell))}
\]
distinct pivot restorations. Moreover, for the aligned schedule of
Section~\ref{sec:schedule} instantiated with any rule in this class,
there is a legal online update sequence whose final single tree-edge
deletion triggers that many distinct restorations in one update.
\end{theorem}

Combined with Proposition~\ref{prop:frozen} for arbitrary fixed rational
$\gamma>1$, Theorem~\ref{thm:pairing-lb} shows that the infimum
leading constant in the square-root exponent over this pairing class is
exactly $\sqrt{2}$ (without asserting a zero-slack upper bound at
$\gamma=1$).

\begin{proof}
Fix the rule. We construct the matching by revealing destination prefixes
to it. The aim is to find many omitted pivots whose walks each contain
many \emph{disjoint} jumps from one step. This lets us count distinct
restorations rather than repeated visits to a gap. All estimates below
hold for sufficiently large $\ell$. Set
\[
  W = \lceil\sqrt{2\ell}\rceil,\qquad
  Q = (16p)^{20(W+1)},
\]
so $\log_2 Q = O_C(W\log(2\ell)) = o(\ell)$. Let $k$ be any integer
matching size in $[\lfloor n/2^{W+7}\rfloor - 1,\lfloor n/2^{W+5}\rfloor]$.
We place $k$ distinct left endpoints near the left end of the path and
assign distinct endpoints in the right half as the rule reads their
prefixes. Completing the unused suffixes cannot change a decision
already made. Thus the construction produces a fixed matching before
the fault is chosen.

Call step $i\ge 1$ \emph{regular} while $i\le W$, its starting interval
width $w = n/\prod_{j<i} d_j$ satisfies $w\ge Q$, and $d_i\le 2^W$; stop
at the first step failing any of these conditions. Since $Q>2^W$, no
regular step is the final field.

\paragraph{Separating siblings by cyclic distribution.}
At step $1$, sources are singleton blocks in the given order. At each later
regular step inside an occupied node interval of width $w$, the incoming
sources form blocks of $p-1$ tied copies of retired anchors (one block
per full star from the previous step), whose exact ranks inside the
interval's left half remain unassigned until now. We may therefore
choose the order of these blocks before exposing the next prefix.
We place all source ranks and previous tail destinations assigned to
this interval in its left half and reserve the right half for active
destinations. We sort current edges by source rank, breaking ties within
a block in a fixed order independent of the child assignment, and distribute them
cyclically among the $b=d_i/2$ rightmost children. Because $b\ge p$, no
two siblings from the same tied block enter the same destination child.

If a visited node at step $i$ holds $a_i$ edges, each chosen child
bucket receives $\lfloor a_i/b\rfloor$ or $\lceil a_i/b\rceil$ edges and
passes $(p-1)\lfloor |\text{bucket}|/p\rfloor$ children to step $i+1$.
Bounding the one-step rounding loss by $2p$ below and $1$ above gives,
after $j\le W$ regular steps at every reached node of width $w'$,
\[
  \left(1-\frac{1}{p}\right)^j k\,2^j \frac{w'}{n} - 2pj
  \le a_{j+1}
  \le k\,2^j \frac{w'}{n} + j.
\]
Whenever $w'\ge Q/2^W$, Bernoulli's inequality gives
$(1-1/p)^j \ge 1-j/p \ge 3/4$: the number of regular steps taken cannot
exceed the number of fields, and the group size is at least four times
that number. Moreover,
$w'/2^{W+9} \ge Q/2^{2W+9} > 2pW+2$. This margin covers both the
accumulated bucket losses and the rounding at the lower endpoint of the
matching-size interval, since the population multiplier on the initial
size is at most one. Thus $a_{j+1} \ge w'/2^{W+8}$
(in particular, every regular node of width $w\ge Q$ has
$a_i \ge w/2^{W+8} > 2^W p^2 \ge d_i p^2$, exceeding its closure
threshold) while the pre-pruning bucket size stays below $w'/4$ (so all
placements fit).

\paragraph{Avoiding repeated ancestors within a walk.}
Separating siblings does not prevent more distant relatives from
meeting again. To control these meetings, we now specify how to order
the blocks. An edge at depth $j$ has at most $2^j$ initial ancestors, and each
initial edge has at most $p^j$ descendants at depth $j$. Call two
distinct blocks at a regular node \emph{conflicting} if some pair of
their edges shares an initial ancestor. Even after earlier merges, the
block conflict degree is at most $\Delta = p(2p)^W$.

At a regular node with $q>1$ blocks, there are at most $q\Delta/2$
conflicting pairs, and under a uniformly random permutation of the
blocks a fixed pair lies within distance $R=2p d_i$ in at most a
$2R/(q-1)$ fraction of permutations. Hence there exists a deterministic
ordering of the blocks in which at most $2\Delta R$ conflicting pairs
lie within distance $R$. Under cyclic distribution across $b=d_i/2$
buckets, every full star of size $p$ spans at most $R$ blocks, and each
conflicting block pair touches at most $p^2$ member pairs, so at most
$2\Delta R p^2 \le 4\Delta p^4 2^W$ stars in this node contain a
conflict. Mark their children \emph{bad} and propagate badness to all
descendants. By induction, every \emph{good} edge at depth $h$ has a
full binary tree of $2^h$ distinct initial ancestors with no
identifications at any intermediate layer.

If $h\le W$ regular steps occur, there are at most $n/Q$ starting nodes
per step. Each conflicting star accounts for at most $p^W$ descendants,
counting the creation of its children as the first branching step.
Hence the total bad population at depth $h$ is at most
\[
  W\frac{n}{Q}\cdot 4\Delta p^4 2^W p^W < \frac{k}{8},
\]
using $W\le 2^W$, $\Delta=p(2p)^W$, and $Q=(16p)^{20(W+1)}$.

\paragraph{From disjoint jumps to distinct restorations.}
First suppose regular steps end because $h=W$ or the next width drops
below $Q$. We complete the remaining suffixes distinctly in the available
right halves. At most $2sk/p\le k/2$ pivots are retained overall, and no
closures occurred before depth $h$. Each eventual omission has a unique
predecessor carrying its pivot at this depth. Thus at least
$k/2 - k/8 > k/4$ omitted pivots descend from good depth-$h$ edges.

For each regular step $i\le h$, we place one unit of weight on the gap
immediately following each step-$i$ source (counting tied sources
separately), for total weight at most $k$. In the cyclic list of step
$i$, two members of the same full group are separated by at least $b$
positions; losing at most $p-2$ preceding tied copies at the right
endpoint still leaves weight at least $b-(p-2)\ge b/p$ spanned by every
step-$i$ child jump. Along a good depth-$h$ edge's ancestry tree, there
are $2^{h-i}$ distinct ancestral children at step $i$. All of them lie
in the same destination bucket of step $i$ (since destination prefixes
are nested), no two can belong to the same star (otherwise they would
share its anchor), and distinct stars in one bucket occupy disjoint
ranges in source order. Therefore their $2^{h-i}$ step-$i$ jumps have
pairwise \emph{disjoint} gap sets. In particular, a gap contributes its
weight at most once per pivot in this count, even if the complete walk
visits it again. Summing over at least $k/4$ good omitted pivots and
averaging over total weight at most
$k$ yields a single gap whose cut triggers at least
\[
  \frac{(k/4)\cdot 2^{h-i}\cdot (b/p)}{k}
  = \frac{d_i\,2^{h-i}}{8p}
\]
distinct pivot restorations. Setting $z=\max_{1\le i\le h}(\log_2 d_i +
h - i)$, if $h=W$ then $z\ge W$; otherwise the next width is below $Q$,
so
\[
  \ell - \log_2 Q
  < \sum_{i=1}^h \log_2 d_i
  \le hz - \frac{h(h-1)}{2}
  \le \frac{(z+1/2)^2}{2},
\]
yielding $z\ge \sqrt{2\ell}-O_C(\log(2\ell))$, and the divisor $8p$ is
absorbed into $O_C(\log(2\ell))$.

If instead regular steps stop because some fanout satisfies $d_i>2^W$
while $h<W$ and $w\ge Q$, every occupied node still holds at least
$w/2^{W+8}$ edges. If any node closes at step $i$, placing all current
destinations in its right half forces at least $w/2^{W+8}\ge
Q/2^{W+8}$ direct jumps over its middle gap. If no node closes, perform
one more cyclic distribution into the $b=d_i/2$ right children (fitting
since the node population is at most $w/16$ and $w/d_i\ge 1$) and
complete suffixes arbitrarily; at least $k/2$ omitted pivots each use
one step-$i$ child jump of weight at least $b/p$, so weighted averaging
gives at least $d_i/(4p) > 2^W/(4p)$ distinct restorations.

\paragraph{Placing the fault in a live version.}
The matching must occur at a birth tick, and the first fault must wait
until that version can answer. We can advance the clock between those
times without touching a single chord in the snapshot.

Let $k_0=\lfloor n/2^{W+5}\rfloor$, choose the largest power of $4$
with $2P\le k_0$ (scheduled since $P\le n$), and set $k=2P-1$ (odd,
inside the allowed range since $2P>k_0/4$). Build the ordered path
$0,1,\ldots,n-1$ by linking $(i,i+1)$ in decreasing order $i=n-2,\ldots,0$
so the Euler-tour marker order is strictly increasing and cutting edge
$(g,g+1)$ separates markers $[0,g]$ from $[g+1,n-1]$. Insert the $k$
hard matching chords (avoiding path edges). The number $n-1+k$ of
elapsed ticks is even. We toggle a spare non-path chord outside the
matching in insert/delete pairs until reaching a multiple $x$ of $P$
with the matching alone present; because the chord count never exceeds
$2P<4P$, all scales strictly larger than $P$ remain identity filters.
At tick $x$, version $V(P,x+3P)$ takes the exact matching snapshot and
is real ($k\ge P$). We continue toggling the spare chord for $3P$ ticks.
Both the alignment and this wait use whole pairs, since the chosen
period is even for sufficiently large inputs. The spare chord was absent
at birth, so its deletion invalidates no frozen record. At tick $x+3P$
we delete the path edge at the hard gap.
Its cut immediately breaks that gap in the fresh first round of
$V(P,x+3P)$, forcing all counted distinct restorations in that single
update before any replacement is linked.
\end{proof}

\subsection{Independent timed-copy schedules}\label{sec:timed-copies}

The number of rebuild levels alone cannot explain a square-root
exponent: the scalar minimum $\min_j j n^{1/j}$ has order $\log n$.
The cost changes if every copy has to forward every tick independently.

\begin{samepage}
\begin{proposition}[Independent recursive copies]\label{prop:timed-copies}
Fix nonincreasing scale sizes $k_0\ge k_1\ge\cdots\ge k_q=1$ with ratios
$b_i=k_i/k_{i+1}$, and write $X=\log_2 k_0$ and $A=\log_2 a$ for an
integer branching factor $a\ge 2$. Suppose on an arbitrarily long
execution every copy at depth $i<q$ forwards every local tick to $a$
independent next-level copies (with no sharing or suppression), must
inspect $\Omega(k_i)$ words at least once every $O(k_{i+1})$ local
ticks, and pays $\Omega(1)$ per bottom tick. Then the worst-case tick
cost is $\Omega(F)$ where
\[
  F = a^q + \sum_{i=0}^{q-1} a^i b_i,
\]
and $\log_2 F \ge \sqrt{2AX} - A/2$. Triangular log-ratios
$\log_2 b_i \approx A(q-i)$ attain $\log_2 F = \sqrt{2AX} + O_a(\log(2+X))$,
whereas constant ratios $b_i=k_0^{1/q}$ yield leading exponent
$2\sqrt{AX}$.
\end{proposition}

\end{samepage}
\begin{proof}
Every copy sees the same number of ticks. We sum the compulsory work
over all copies and divide by the length of the execution. As boundary
terms vanish, this gives a lower bound of
$\Omega(a^q + \sum_{i<q} a^i (k_i/k_{i+1})) =
\Omega(F)$ on the maximum tick cost (any linear-size scan per level
contributes $O(F)$ per tick when paced uniformly over its corresponding
rebuild deadline $k_{i+1}$).

How much total log-width can a given cost buy? Put $z=\log_2 F$.
Then $a^q\le F$ and $a^i b_i \le F$ give
$\log_2 b_i \le z - Ai$ for every $0\le i<q$, so
\[
  X = \sum_{i=0}^{q-1}\log_2 b_i
    \le qz - \frac{Aq(q-1)}{2}
    \le \frac{(z+A/2)^2}{2A},
\]
yielding $z\ge \sqrt{2AX}-A/2$. Choosing the least $q$ with
$Aq(q+1)/2\ge X$ and setting $\log_2 b_i\approx A(q-i)$ matches this up
to $O_a(\log(2+X))$. Indeed, for positive total width, subtract the same
share of the excess width from each proposed log-ratio. Minimality of
the depth makes this share smaller than the last log-ratio. The adjusted
widths sum to the target and no summand exceeds the bottom term. If
integer scales are required, rounding intermediate sizes up changes each
ratio by at most a factor of two. For equal ratios $\log_2 b_i = X/q$,
minimizing $A(q-1)+X/q$ over positive integer depths gives leading term
$2\sqrt{AX}$, up to a bounded additive term for fixed branching factor.
\end{proof}

The aligned schedule of Section~\ref{sec:schedule} does not satisfy
the all-copies forwarding premise of Proposition~\ref{prop:timed-copies}:
replay is strictly local to each version and never fans out recursively
to descendants. Consequently, there is no schedule-only square-root
barrier for our aligned framework. A frozen round with the same shrinkage,
crossing and one-deletion guarantees, a suspendable near-linear build,
and polylogarithmic worst-case work per fault including enumeration of
all releases would give deterministic
polylogarithmic worst-case connectivity via Sections~\ref{sec:filter}--\ref{sec:tour}.

\subsection{Other architectural boundaries}\label{sec:boundaries}

Two other restrictions on how information is stored can also be costly.
Neither is forced by the connectivity problem.
\begin{itemize}
\item \emph{Empty-cell suppression alone is insufficient for linear space.}
  On $n=t^2$ vertices partitioned into $t$ groups of size $t$, placing
  one edge between every unordered pair of distinct groups yields
  $\Theta(n)$ edges, yet paying full side lengths for every occupied
  grid square at that single scale costs $\Theta(n^{3/2})$ words. Our
  direct algorithm avoids any spatial certificate grid, and the optional
  routed variant of Section~\ref{sec:routing} achieves current-edge
  space via compact solvers.
\item \emph{Standalone exact subset summaries.} Any deterministic data
  structure summarizing a subset $S$ of a universe of size $u$ that
  detects emptiness, returns an element of $S$ when nonempty, and
  supports deleting the returned element \emph{from the summary alone}
  requires at least $u$ bits, because iterating report-and-delete
  recovers $S$ uniquely (and all subsets occur as edges of a single star
  across a cut). Likewise, any nonadaptive family of tests hitting every
  nonempty subset in a singleton requires at least $u$ tests (repeatedly
  remove a singleton hit from the universe). Neither bound restricts
  interactive access to auxiliary structures.
\end{itemize}
In particular, Theorem~\ref{thm:pairing-lb} and
  Proposition~\ref{prop:timed-copies} do not rule out deterministic
  polylogarithmic worst-case dynamic connectivity via adaptive
  destination partitions, alternative cut representations, top trees,
  low-congestion routings, or deterministic expander decompositions.

\section{A conditional short-cycle reduction}\label{sec:shortcycle}

The ordered input itself does not force high congestion. If we group
nearby chord endpoints before deciding which chords to omit, a cycle
among the groups certifies any one of its edges. Edge-disjoint cycles
then limit sharing. The algorithmic question is how quickly we can find
enough of them.

\begin{theorem}[Conditional short-cycle reduction]\label{thm:shortcycle}
Suppose there is a deterministic static algorithm that, given any
multigraph with $k\le n^2$ named edges, maximum degree at most $32$, and
at most $k/4$ vertices, outputs at least $k/J$ edge-disjoint simple
cycles (allowing loops and parallel pairs) in $O(kU)$ worst-case time
and $O(k\polylog n)$ words, where $J=\polylog n$ and $U\ge 1$ is
polynomially bounded (with computable upper bounds within the $O(n)$
initialization budget). Then deterministic fully dynamic connectivity
admits $O(U\polylog n)$ worst-case update time, $O(\log n)$ query time,
$O(n)$ empty initialization, $(n+m)\polylog n$ current-edge space, and
at most two spanning-forest changes per update.
\end{theorem}

\begin{proof}
Consider one frozen round on $k$ chords. If $k<16$, we close every
chord directly. Otherwise we sort the $2k$ chord incidences by rank,
breaking ties deterministically, and group them into
consecutive blocks of $32$ incidences (allowing one smaller final
block). Contract each block into a single vertex while preserving all
$k$ named edges, producing a multigraph of maximum degree at most $32$
and at most $\lceil 2k/32\rceil = \lceil k/16\rceil \le k/4$ vertices.

The assumed routine gives at least $k/J$ edge-disjoint simple cycles.
We omit one pivot chord from each cycle. The remaining edges
of the cycle together with the within-block jumps connecting pairs of
incidences at each cycle vertex certify that pivot. Because the cycles
are edge-disjoint, every original chord belongs to at most one
certificate, and every gap is internal to at most one block span, so at
most $32$ certificates traverse any gap (even when a high-degree vertex
rank spans multiple blocks). We store reverse pointers by edge and by
dyadic jump subintervals; killing a certificate sets a single dead flag
and releases its pivot without traversing the cycle.

Repeating the round on the retained chords costs more in construction
time but does not multiply the number of releases. We use at most
$\lceil 3J\rceil$ rounds within one version, reducing the surviving
fraction to at most $(1-1/J)^{\lceil 3J\rceil} \le e^{-3} < 1/8$. By
additive propagation across at most $\lceil 3J\rceil(L+1)$ rounds,
setting $B > 2 + 17\cdot 32\lceil 3J\rceil(L+1) = \polylog n$ suffices
in Section~\ref{sec:schedule}. We run the static routine in a private
arena, allowing $O(BU\polylog n)$ RAM steps per tick and suspending it
between ticks. We charge snapshot enumeration separately and initialize
scratch space incrementally within the $O(k\polylog n)$ bound. The space and
draining analysis of Lemma~\ref{lem:space} depends only on the
initialized space bound, giving $O(U\polylog n)$ worst-case updates and
the stated query, initialization, space, and recourse bounds.
\end{proof}

\paragraph{Existence and comparison with short-cycle tradeoffs.}
The required cycle collection always exists for $J=O(\log(2k))$: while
at least $k/2$ edges remain, extract any loop or parallel pair; in a
simple graph with at most $k/4$ vertices and at least $k/2$ edges,
iteratively peeling vertices of degree at most $2$ leaves a nonempty
subgraph of minimum degree at least $3$ (the last vertex would delete no
edges, so peeling can remove strictly fewer than $2(k/4)=k/2$ edges).
A breadth-first tree from any vertex in this core encounters a cycle of
length at most $2\lceil\log_2(2k)\rceil+1$, yielding at least
$k/(4\lceil\log_2(2k)\rceil+2)$ edge-disjoint cycles in quadratic time
and linear space. Thus the static obstacle is purely computational.
Existing fast short-cycle decompositions---such as the randomized
length--time tradeoff of Liu, Sachdeva, and Yu~\cite{lsy} and the
deterministic constructions of Parter and Yogev~\cite{py}---trade faster
construction against substantially longer cycles or leftover edges, and
therefore do not directly supply a deterministic polylogarithmic-$J$
routine with polylogarithmic $U$.

\section{Executable model and finite verification}\label{sec:verify}

The most delicate transitions occur when a snapshot is still being read
or a new version takes over. We test these transitions directly and
compare the maintained forest with the graph after updates.
The companion program \texttt{verify.py} (standard-library Python~3)
implements the explicit $\gamma=7/4$ algorithm (\texttt{Connectivity(n)}) and
its one-path routed variant (\texttt{Routed(n)}) inside a delimited
syntax-tree-instrumented machine region. Run the standard suite with
\begin{verbatim}
OMP_NUM_THREADS=1 python3 -I -B -W error verify.py
\end{verbatim}
and optionally append \texttt{--extended} to also execute a
default-parameter $n=100$ full-star, rebuild, adaptive-replacement, and
arena-drain regression.

\subsection{Logical work and space accounting}\label{sec:accounting}

We measure logical work rather than elapsed time. Inside the counted
machine region, there are no hash tables, random
choices, variable-width host sorts, unbounded slices, or history copies;
the sole comprehension initializes the $n$ loop markers within the
initial $O(n)$ pool reserve. Every routine entry and loop iteration
increments the dispatch counter, every word initialization or release
charges $1$, and every chunk-potential limb operation charges $b+8$
where $b=2+\lfloor 8pL\cdot\mathrm{bitlength}(2p)/L\rfloor$.

Logical storage reserves $256n+1024(L+1)^3+512\cdot\#\text{scales}$
words for the direct tour pool, handles, control stack, limb scratch,
and scale descriptors, plus explicit per-object slot charges for tries,
chains, piece-map nodes, log items, seeds, labels, virtual edges, full
groups, rounds, and $10+b$-slot chunks. Each version enforces the exact
build quota $Q_{\mathrm{build}}$ of Lemma~\ref{lem:snapshot}, verifies
completion before replay, and checks exact replay count $2P$ before live
service.

\paragraph{Which storage counts are independent?}
The model excludes Python's garbage-collection latency and object
layouts. In \texttt{usage(ds)} and its routed counterpart, the observer
independently walks and recounts every reachable
node of the raw forest and chord tries (and explicit compact-tour
markers) and asserts exact equality with \texttt{raw\_arena.size}; for
per-version private arenas and pending retirement drains, it sums the
maintained logical arena counters (\texttt{v.a.size} and
\texttt{s.drain}) together with \texttt{ds.fixed} rather than traversing
Python's internal object graph. Likewise, the executable implements the
explicit $\gamma=7/4$ construction (not general rational $\gamma$), and
large-period $P>n$ reclamation is established analytically by
Lemma~\ref{lem:space} rather than exercised at asymptotic sizes.

\subsection{Verification results}\label{sec:results}

Table~\ref{tab:verify} separates the standard graph sequences from the
additional dense-graph run. Both the standard and \texttt{--extended}
invocations of \texttt{verify.py} exited with status~$0$ and no warnings.

\begin{table}[htbp]
\centering
\caption{Summary of finite verification runs in \texttt{verify.py}
(\texttt{OMP\_NUM\_THREADS=1 python3 -I -B -W error}).}
\label{tab:verify}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Measurement & Standard suite & Extended $n=100$ default run \\
\midrule
Graph sequences & 5,318 & 1 ($K_{100}$ build, churn, empty, drain) \\
Updates executed & 67,624 & 10,112 \\
Total logical dispatches & 72,604,850 & 946,074,107 \\
Maximum dispatches per update & 188,083 & 28,219,921 \\
Peak reserved logical words & 484,637 & 19,065,555 \\
Forest edge replacements & 11,707 & 64 \\
Connectivity queries checked & 1,588,271 & 784,958 \\
Full star groups formed & 4,085 & 3,833 \\
Version handoffs & 108,922 & 13,515 \\
Replay applications & 57,332 & 51,402 \\
Initial empty reserve / after drain & --- & 774,152 / 774,152 \\
\bottomrule
\end{tabular}
\end{table}

The graph sequences in Table~\ref{tab:verify} exercise several components
at once. The standard suite also includes the following targeted checks.
\begin{itemize}
\item exact integer parameter, window slack, chunk recurrence, deadline,
  and triangular composition checks up to $\ell=2^{18}$, together with
  symbolic obstruction scale inequalities up to $\ell=2^{22}$ and exact
  rational-potential mean identities;
\item static frozen-round checks expanding virtual walks independently
  and matching forward DAG reachability against exact chord/gap
  dependencies at $k=0,1$, exact threshold $d_1 p^2$ versus $d_1 p^2+1$,
  disjoint matchings ($n=32{,}768$), multi-layer targets, window resets,
  and multi-chunk synthetic groups;
\item an interleaved delayed-snapshot test ($1{,}976$ keys, build quota
  $375$, $17$ first-write shadow records) under concurrent tour
  rotations and key mutations crossing the cursor in both directions;
\item an aligned-path single-gap test releasing all seven distinct
  omitted pivots in one deletion;
\item a supplementary small-group run ($n=12$, $1{,}237$ extra stars)
  forcing deeper label sharing and window resets at small sizes; and
\item full routed-trie regressions at $n\in\{2,7,12\}$ checking
  every subtree's union-of-forests invariant, implicit-prefix ranks,
  one-deletion/one-insertion deltas, and exact return to empty word
  reserves ($28{,}683$, $130{,}827$, and $225{,}291$ words,
  respectively).
\end{itemize}
In the optional \texttt{--extended} regression on $n=100$ under
unmodified default parameters, building $K_{100}$ ($4{,}950$ edges,
exceeding the first-step star threshold $d_1 p^2 = 32\cdot 12^2 =
4{,}608$) exercises $3{,}833$ live full-star groups, $13{,}515$ version
handoffs, $51{,}402$ replay applications, $64$ adaptive forest-edge
replacements, complete deletion, and draining of all pending arenas back
to the exact initial reserve (from $853{,}685$ words immediately upon
emptying back to $774{,}152$ words once pending drains finish). Finite
tests cannot prove asymptotic bounds; the derivations in
Sections~\ref{sec:frozen}--\ref{sec:shortcycle} establish the theorems.

\paragraph{Lean~4 formalization.}
The companion archive \texttt{DeterministicDynamicConnectivity.tar.gz}
provides a partial Lean~4 formalization of discrete components of the
twelve numbered statements (exported under
\texttt{DeterministicDynamicConnectivity.\allowbreak main\_theorem}
together with concrete applications in
\texttt{DeterministicDynamicConnectivity.\allowbreak nonVacuity}). As
documented in \texttt{SCOPE.md} inside the archive, the formalization is
partial and does not establish end-to-end word-RAM running times, online
Euler-tour maintenance, or full worst-case space bounds for the online
data structure.

\section*{Author Contributions and Use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the
algorithmic framework and proof strategy, reviewed and revised the
manuscript and the Lean 4 formalization scope, and take responsibility
for the content of the paper. AI tools (Antigravity and Codex) assisted
with proof exploration, Lean 4 formalization, verification scripting,
and manuscript preparation.


\begin{thebibliography}{99}
\small
\setlength{\itemsep}{4.5pt plus 1pt minus 1pt}

\bibitem{chang}
Yi-Jun Chang and Thatchaphol Saranurak.
\doi{10.1109/FOCS46700.2020.00043}{Deterministic distributed expander
decomposition and routing with applications in distributed derandomization}.
In \emph{FOCS}, pp.~377--388, 2020. \arxiv{2007.14898}.

\bibitem{balanced}
Julia Chuzhoy, Yu Gao, Jason Li, Danupon Nanongkai, Richard Peng,
and Thatchaphol Saranurak.
\doi{10.1109/FOCS46700.2020.00111}{A deterministic algorithm for balanced
cut with applications to dynamic connectivity, flows, and beyond}.
In \emph{FOCS}, pp.~1158--1167, 2020. \arxiv{1910.08025}.

\bibitem{ehl25}
Antoine El-Hayek, Monika Henzinger, and Jason Li.
\doi{10.1137/1.9781611978322.22}{Fully dynamic approximate minimum cut
in subpolynomial time per operation}.
In \emph{SODA}, pp.~750--784, 2025. \arxiv{2412.15069}.

\bibitem{ehl26}
Antoine El-Hayek, Monika Henzinger, and Jason Li.
\doi{10.1137/1.9781611978971.25}{Deterministic and exact fully-dynamic
minimum cut of superpolylogarithmic size in subpolynomial time}.
In \emph{SODA}, pp.~613--663, 2026. \arxiv{2512.13105}.

\bibitem{egin}
David Eppstein, Zvi Galil, Giuseppe F. Italiano, and Amnon Nissenzweig.
\doi{10.1145/265910.265914}{Sparsification---a technique for speeding up
dynamic graph algorithms}. \emph{Journal of the ACM}, 44(5),
pp.~669--696, 1997.

\bibitem{gkkt}
David Gibb, Bruce Kapron, Valerie King, and Nolan Thorn.
Dynamic graph connectivity with improved worst case update time and
sublinear space. Preprint, 2015. \arxiv{1509.06464}.

\bibitem{hierarchy}
Gramoz Goranci, Harald R\"acke, Thatchaphol Saranurak, and Zihan Tan.
\doi{10.1137/1.9781611976465.132}{The expander hierarchy and its
applications to dynamic graph algorithms}.
In \emph{SODA}, pp.~2212--2228, 2021. \arxiv{2005.02369}.

\bibitem{jst}
Wenyu Jin, Xiaorui Sun, and Mikkel Thorup.
\doi{10.1137/1.9781611977912.107}{Fully dynamic min-cut of
superconstant size in subpolynomial time}.
In \emph{SODA}, pp.~2999--3026, 2024. \arxiv{2401.09700}.

\bibitem{kkm}
Bruce M. Kapron, Valerie King, and Ben Mountjoy.
\doi{10.1137/1.9781611973105.81}{Dynamic graph connectivity in
polylogarithmic worst case time}.
In \emph{SODA}, pp.~1131--1142, 2013.

\bibitem{lsy}
Yang P. Liu, Sushant Sachdeva, and Zejun Yu.
\doi{10.1137/1.9781611975482.161}{Short cycles via low-diameter
decompositions}. In \emph{SODA}, pp.~2602--2615, 2019.
\arxiv{1810.05143}.

\bibitem{mg}
Simon Meierhans and Maximilian Probst Gutenberg.
\doi{10.1137/1.9781611978971.220}{Dynamic connectivity with expected
polylogarithmic worst-case update time}.
In \emph{SODA}, pp.~6184--6198, 2026. \arxiv{2510.08297}.

\bibitem{pruning}
Simon Meierhans, Maximilian Probst Gutenberg, and Thatchaphol Saranurak.
\doi{10.1137/1.9781611978971.103}{Expander pruning with polylogarithmic
worst-case recourse and update time}.
In \emph{SODA}, pp.~2792--2823, 2026. \arxiv{2504.00544}.

\bibitem{mgy}
Simon Meierhans, Maximilian Probst Gutenberg, and Yu-Cheng Yeh.
Dynamic connectivity, minimum spanning tree, and 2-edge connectivity
with polylogarithmic worst-case update time.
In \emph{FOCS}, 2026. \arxiv{2610.00491}.

\bibitem{nsw}
Danupon Nanongkai, Thatchaphol Saranurak, and Christian Wulff-Nilsen.
\doi{10.1109/FOCS.2017.92}{Dynamic minimum spanning forest with
subpolynomial worst-case update time}.
In \emph{FOCS}, pp.~950--961, 2017. \arxiv{1708.03962}.

\bibitem{py}
Merav Parter and Eylon Yogev.
\doi{10.4230/LIPIcs.ICALP.2019.89}{Optimal short cycle decomposition in
almost linear time}. In \emph{ICALP}, LIPIcs 132, pp.~89:1--89:14, 2019.

\bibitem{wn}
Christian Wulff-Nilsen.
\doi{10.1145/3055399.3055415}{Fully-dynamic minimum spanning forest
with improved worst-case update time}.
In \emph{STOC}, pp.~1130--1143, 2017. \arxiv{1611.02864}.

\end{thebibliography}
\end{document}